\documentclass[11pt,a4paper]{article}
\usepackage[left=29mm,right=29mm,top=30mm,bottom=28mm,headheight=16pt,headsep=13pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{ink}{HTML}{162C40}
\definecolor{teal}{HTML}{125E64}
\hypersetup{colorlinks=true,citecolor=teal,linkcolor=teal,urlcolor=teal,
 pdftitle={A parity law for Lev's covering threshold for zero-sum-free sequences},
 pdfsubject={Subsequence sums in abelian groups}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\tri}[1]{\tfrac{#1(#1+1)}{2}}
\newcommand{\LC}{\mathcal L_C}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\def\ps@preprint{\def\@oddhead{\small\sffamily\color{teal}ADDITIVE COMBINATORICS\hfill\color{ink}SUBSEQUENCE SUMS}
\def\@oddfoot{\small\sffamily\color{ink}Preprint\hfill\thepage}
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\allowdisplaybreaks[1]
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink} A parity law for Lev's covering threshold\\[4pt]
for zero-sum-free sequences\par}
\vspace{9pt}
{\small\sffamily 28 December 2026 \quad$\cdot$\quad AI-generated preprint \quad$\cdot$\quad Not peer reviewed\par}
\end{center}
\begin{abstract}
Let \(P\) be the set of subsequence sums of a zero-sum-free sequence of
length \(n\) in an abelian group, and let \(U\) be the corresponding set
for its support. Both sets contain zero. Lev's structure theorem gives a
long progression \(D\) such that \(U+D\subseteq P\setminus\{0\}\) and
\(U\) is covered by at most \(C-1\) translates of \(D-D\), with centres
in \(U\) including zero. We determine, to within a bounded error for
each fixed \(C\ge2\), the largest bound on \(|P|\) guaranteeing this
joint conclusion. It is \(Cn+O_C(1)\) for odd \(C\) and
\(Cn-C\sqrt{2n}+O_C(1)\) for even \(C\). The parity distinction comes
from a rigidity property of maximal families of disjoint translates.
For every \(C\) and every \(n\ge24C^2\) we give a finite abelian
counterexample to the proposed bound \(Cn-(C-1)^2\) in Remark~4 of
Lev's preprint, with both conclusions retained. We also determine the
exact thresholds for \(C=2\) and \(C=3\). The main results are
formalized in Lean.
\end{abstract}

\section{Two conditions on the same progression}\label{sec:intro}

For a finite sequence \(A\) in an abelian group \(G\), let \(\Sigma(A)\)
consist of all sums over subsets of its positions, including the empty
sum. Write
\[
 P=\Sigma(A),\qquad U=\Sigma(\supp A).
\]
In \(U\) each distinct value may be used only once. We assume throughout
that \(A\) is zero-sum-free, meaning that only the empty choice has sum
zero. Write \([a,b]\) for an interval of integers and
\([a,b]c=\{ic:a\le i\le b\}\). Orders may be infinite.

For integers \(C\ge2\) and \(n=|A|\), say that \(A\) has property
\(\LC\) if there are a term \(c\) of \(A\), a positive integer \(\ell\)
and a set \(X\) satisfying
\begin{equation}\label{eq:def}
\begin{gathered}
 \ell>n-C\sqrt{6n},\qquad \ord(c)>\ell+1,\qquad
 0\in X\subseteq U,\qquad |X|\le C-1,\\
 D=[1,\ell]c,\qquad U+D\subseteq P\setminus\{0\},\qquad
 U\subseteq X+D-D .
\end{gathered}
\end{equation}
We call the two inclusions expansion and covering. With this notation,
Lev \cite[Theorem~1]{lev} proved \(\LC\) when \(n\ge(4C)^3\) and
\(|P|<Cn-C^2\sqrt{6n}\). In Remark~4 of the same preprint he proposed
relaxing the size hypothesis to \(|P|\le Cn-(C-1)^2\).

Even when \(P\) is an interval, expansion can limit the length of \(D\)
so severely that covering fails. For instance, take \(n-1\) copies of
\(1\) and one copy of \(n-1\) in \(\Z\), with \(n\ge3\). Then
\(P=[0,2n-2]\) and \(n\in U\). At \(C=2\) we have \(X=\{0\}\).
Expansion from \(n\) requires \(\ell c\le n-2\), while covering \(n\)
requires \((\ell-1)c\ge n\). Thus the proposed bound already fails
at \(2n-1\). This example also separates the question in
\eqref{eq:def} from the question of decomposing \(P\) into few
progressions with a common difference, mentioned in the same remark.

Let \(f_C(n)\) be the least \(|P|\) of a failure of \(\LC\), minus one,
over all abelian groups. Equivalently it is the largest integer \(M\)
for which \(|P|\le M\) guarantees \(\LC\). The examples below establish
existence in all the ranges where we use this notation.

\newpage
\begin{theorem}[Parity law]\label{thm:parity}
Let \(C\ge2\), \(n\ge24C^2\), and put
\[
 B_C(n)=
 \begin{cases}
 Cn &\text{if \(C\) is odd},\\
 Cn-C\sqrt{2n}&\text{if \(C\) is even}.
 \end{cases}
\]
Then
\begin{equation}\label{eq:parity}
 B_C(n)-128C^5-1\ \le\ f_C(n)\ \le\ B_C(n)+5C .
\end{equation}
In particular \(f_C(n)=B_C(n)+O_C(1)\) as \(n\to\infty\).
\end{theorem}

\begin{theorem}[Finite counterexamples]\label{thm:examples}
For every \(C\ge2\) and \(n\ge24C^2\) there is a zero-sum-free
sequence of length \(n\) in a finite abelian group for which
\(|P|\le Cn-(C-1)^2\) and \(\LC\) fails.
\end{theorem}

Our reference for the precise wording and numbering of the question
is \cite[p.~3]{lev}, version~1. Theorem~\ref{thm:examples} includes
every length in the range of Lev's theorem and tests the proposed
replacement with the entire conclusion of that theorem unchanged. We
make no additional demand of disjointness on the translates at the
centres. Lev's proved result is unaffected.

\begin{theorem}[The first two parameters]\label{thm:exact}
Define
\[
 d(T)=\left\lfloor\frac{1+\sqrt{1+8T}}2\right\rfloor,\qquad
 T_*(n)=\min\{T\in\Z_{\ge0}:T+2d(T)\ge n\}.
\]
Then
\[
 f_2(n)=n+T_*(n)\quad(n\ge10),\qquad
 f_3(n)=3n-8\quad(n\ge1728).
\]
In each case the first failure can occur in a finite cyclic group.
\end{theorem}

\paragraph{Why parity enters.}
Lev's transfer operation supplies a term \(c\) of high multiplicity
in a sequence with the same support and possibly fewer sums.
It gives a length \(b\) for which expansion holds. A maximal packing of
translates of \([1,b]c\), starting at points of \(U\) and including
the translate at zero, supplies a cover. In the range of interest,
failure forces every such packing to have exactly \(C\) members.
If many positions remain after removing the copies of \(c\), there
are many possible starts in each occupied coset of \(\langle c\rangle\).
We prove that this forces \(\ord(c)<3b\) and exactly two members
of the packing in every occupied coset. This gives the parity law for
odd \(C\). For even \(C\), we bound the number of terms outside
\(\langle c\rangle\) and use the distinct positive weights inside it
to obtain the coefficient of \(\sqrt n\).

Section~\ref{sec:two} treats \(C=2\) using Lev's earlier rectification
theorem. Section~\ref{sec:examples} gives the other counterexamples.
Sections~\ref{sec:transfer}--\ref{sec:coefficient} prove the lower
bound in Theorem~\ref{thm:parity}. The exact threshold at three
requires a separate argument in Sections~\ref{sec:core}--\ref{sec:strip}.
In particular, the error term in \eqref{eq:parity} plays no role in
that argument.

\section{The exact threshold at two}\label{sec:two}

Fix \(n\ge10\). The \(n+1\) partial sums, including zero, are distinct.
Thus the range \( |P|<2n\) splits into the layers
\(|P|=n+T+1\), \(0\le T\le n-2\). We show that a layer contains
a failure exactly when \(T+2d(T)\ge n\).

By Lev's rectification theorem \cite[Theorem~2]{few}, the terms
are \(x_1c,\ldots,x_nc\), with \(1=x_1\le\cdots\le x_n\) integers,
\(L=\sum x_i<\ord(c)\) and \(P=[0,L]c\). Hence \(L=n+T\). If
\(j\) counts the distinct weights and \(S\) is their sum, then
\[
 \binom j2\le\sum_i(x_i-1)=T,\qquad j\le d(T),\qquad S\le T+j .
\]
When \(T+2d(T)<n\), we have \(2S<L\). Take \(\ell=L-S\).
Since \(U\subseteq[0,S]c\), both inclusions hold with \(X=\{0\}\).
Also \(\ell+1\le L\) and
\(\ell\ge n-d(T)>n-2\sqrt{6n}\).

Conversely, suppose \(T+2d(T)\ge n\), set \(d=d(T)\) and
\(r=T-\binom d2\), so \(0\le r<d\). Use the weights
\begin{equation}\label{eq:two-list}
 \underbrace{1,\ldots,1}_{n-d+1},\quad
 2,3,\ldots,d-1,\quad d+r
\end{equation}
in \(\Z/(2L+1)\Z\), where \(L=n+T\). Here \(d\ge2\) and
\(2d-1\le n-d+2\), by \(n\ge\max(10,2+\binom d2)\).
Every added weight is at most one more than the number of ones.
Thus the ordinary sums fill \([0,L]\) and the sequence is zero-sum-free.
The support sum \(S=T+d\) satisfies \(2S\ge L\).
For any proposed term \(a\), expansion from \(S\) forces
\(S+\ell a\le L\) as integers. Indeed, each new step from \([0,L]\)
is at most \(2L\), so cannot wrap around. Covering now requires
\(S\le(\ell-1)a\), since all differences have absolute value at most
\(L\). The inequalities contradict \(2S\ge L\).

Since \(T_*(n)\le n-2\), this proves the first formula in
Theorem~\ref{thm:exact} and gives the finite examples at \(C=2\).
For \(n=512\) one has \(d(451)=d(452)=30\) and \(T_*=452\).
The last safe cardinality is \(964\), and \eqref{eq:two-list} gives
\(965\) sums in \(\Z/1929\Z\).

For completeness, put \(T=T_*(n)\) and \(d=d(T)\).
The function \(T+2d(T)\) increases by at most three per step, so
\(n\le T+2d\le n+2\). Since \(T<\binom{d+1}2\), we have
\(\sqrt{2n}<d+3\), while \(d\le1+\sqrt{2n}\). Thus
\(-2\le T+2\sqrt{2n}-n\le8\), enough for \eqref{eq:parity}.

\section{Finite examples with several cosets}\label{sec:examples}

Assume \(C\ge3\) and \(n\ge24C^2\). The required length in
\eqref{eq:def} exceeds \(n/2\). The following construction uses
integers \(q\ge2\), \(h\ge2\) and distinct offsets \(s_i\bmod h\)
for \(0\le i<q\). Take the abelian group with generators \(c,y\)
and relations
\[
 hc=0,\qquad qy=\left(1-\sum_{i=0}^{q-1}s_i\right)c .
\]
Every element is uniquely \(ry+tc\), \(0\le r<q,\ 0\le t<h\),
by reducing the two coordinates in this order. Thus \(c\) has order
\(h\). Call the coset with first coordinate \(r\) layer \(r\).

Take \(q\) outer terms \(y_i=y+s_ic\). Their sum is \(c\), and
a choice of outer terms belongs to layer zero only when all or none
are taken. For the inner terms take \(b\) extra copies of \(c\) and
one copy of each \(wc\) for \(w\) in a set of \(d\) positive integers
containing \(1\). Choose these weights so that their subset sums
fill \([0,F]\), with \(b+d+q=n\) and \(b+F+1<h\). Then the sequence
is zero-sum-free and
\begin{equation}\label{eq:zero}
 P_0=[0,b+F+1]c,\qquad U_0=[0,F+1]c ,
\end{equation}
where a subscript denotes intersection with a layer.
In both constructions \(F+1\le b+1\) and \(h\ge2b+1\).

We first eliminate every inner step \(wc\) with \(w\ge2\).
Start at \((F+1)c\in U_0\). At step \(s=\lceil(b+1)/w\rceil\)
the integer coordinate is in \([b+F+2,b+F+1+w]\).
If this reaches \(h\), reduce the starting coordinate by
\(F+1+sw-h\), a number between \(0\) and \(F+1\) since \(sw\le b+w\)
and \(w\le F\le b\). We then hit zero. Otherwise we have already
left \(P_0\). In either case \(s\le\lceil(b+1)/2\rceil\le n/2\).
For the step \(c\), \eqref{eq:zero} forces \(\ell\le b\) by the
same first exit, which may itself be zero.

\subsection{Odd parameters}
Write \(C=2q-1\) and take
\[
 d=C-1,\qquad b=n-d-q,\qquad h=2b+1,\qquad s_i=ib .
\]
The offsets are distinct since \(\gcd(b,h)=1\) and \(q<h\).
The weights \(1,\ldots,d\) give \(F=\tri d\).
Here \(b\ge F+3\) and \(2q+1\le n/2\) by the hypothesis on \(n\).

For \(i<q-1\), start at \((F+1)c-y_{i+1}\), using the inner support
and all outer terms except \(y_{i+1}\). Adding \(y_i\) gives
\((b+F+2)c\), outside \(P_0\). To rule out the last term, put
\(J=\binom q2\). Since \(2b\equiv-1\bmod h\),
\[
 2q\,y_{q-1}=(2-J)c .
\]
If \(q\ge3\), start at \((J-2)c\in U_0\) to hit zero. If \(q=2\),
start at \((F+1)c-y_0\). The first step \(y_1\) reaches
\((b+F+1)c\), and four more steps reach \((b+F+2)c\).

This leaves only \(c\). In a nonzero layer \(r\), each support sum
uses a nonempty proper subset of the \(q\) outer terms. Some two
consecutive indices differ in membership. Swapping them changes the
sum by \(\pm bc\). Hence each possible centre in \(U_r\) misses
another point of \(U_r\) at radius \(b-1\). We need at least two
centres in each such layer and one in layer zero, a total of \(C\).
Finally,
\[
 |P|\le b+F+2+(q-1)(2b+1)
       =Cn-C^2+q+1\le Cn-(C-1)^2 .
\]

\subsection{Even parameters}
Let \(C=2q\), \(q\ge2\). Take the largest \(d\) such that
\(\tri d\le n-q-d\), and put
\[
 b=n-q-d,\qquad r=b-\tri d,\qquad h=2b+2 .
\]
Then \(d\ge2C\ge8\) by testing \(2C\), and \(0\le r\le d+1\)
by maximality. The weights \(1,\ldots,d-1,d+r\) fill \([0,b]\)
since \(d+r\le2d+1\le1+\binom d2\). Thus \(F=b\).
Use the offsets
\[
 0,\quad b+1,\quad 1,2,\ldots,q-2 .
\]
In layer \(i\), \(1\le i<q\), choose \(i-1\) of the last \(q-2\)
terms and either of the first two. Adding \([0,b]c\) to these two
choices shows that \(U_i\) fills the layer. In particular the
negative of each outer term lies in \(U\), excluding all outer steps.

With step \(c\), every nonzero layer needs two centres since
\(2\ell-1<h\). So does layer zero, since its prescribed centre
zero misses \((b+1)c\). In all, \(2q=C\) centres are necessary.
The count is
\[
 |P|=qh=C(n-q-d+1)\le Cn-(C-1)^2.
\]
Moreover \(2n=d(d+1)+2r+2d+2q\le(d+4)^2\), giving the desired
upper estimate in \eqref{eq:parity}. This proves
Theorem~\ref{thm:examples} and the upper bounds for all \(C\).

\section{Transfer and a packing of translates}\label{sec:transfer}

We now prove the lower bounds. The following estimates for a
zero-sum-free sequence \(S\) are useful. If \(S\) is split into two
subsequences \(A,B\) and no term has multiplicity greater than \(r\ge1\),
then
\begin{equation}\label{eq:growth}
 |\Sigma(S)|\ge|\Sigma(A)|+|\Sigma(B)|-1,\qquad
 |\Sigma(S)|\ge 1+\frac{|S|^2}{6r}.
\end{equation}
The first inequality is the unique-representation bound at zero
\cite[Lemma~2]{lev}. For the second, partition \(S\) into \(r\)
sets by separating repeated terms. Apply the first inequality,
the set bound of Gao et al.\ \cite[Theorem~1.1]{gao}
(also \cite[Lemma~3]{lev}), and Cauchy--Schwarz.
For the finite-group bound, the subgroup generated by the terms
has a finite quotient injective on its finite set of subsums.
Reduce its free coordinates modulo a sufficiently large integer
and keep the torsion coordinates unchanged.
A useful feature of \eqref{eq:growth} is that a small number of
deleted positions costs little in the quadratic estimate.

\subsection{The reduction}
Starting with a failure of length \(n\), apply Lev's transfers
\cite[Section~5]{lev}. We give details since stability will be used
again at \(C=3\). If terms \(x\ne y\) have multiplicities \(a,d\) and
\(ux=vy\) for \(1\le u\le a+1\), \(1\le v\le d-1\), replace the
multiplicities by \(a+u,d-v\) whenever \(u>v\) or
\(u=v>d-a\). Each new sum using more than \(a\) copies of \(x\)
can use \(v\) copies of \(y\) in place of \(u\) copies of \(x\).
Consequently nonempty sums can only disappear, and the support
is unchanged. The length increases, or the length stays fixed and
the sum of squared multiplicities increases. The length is bounded
by the original number of sums, so this ends at a stable sequence.

Write \(S\) for the resulting sequence, \(N=|S|\ge n\), \(P=\Sigma(S)\),
\(p=|P|\) and \(U=\Sigma(\supp S)\). The function
\(t-C\sqrt{6t}\) increases for \(t\ge24C^2\). Thus a solution of
\eqref{eq:def} for \(S\) would also work for the original sequence.
Let \(c\) have maximum multiplicity \(m\) in \(S\), and write
\[
 S=c^m\rho,\qquad R=|\rho|=N-m,\qquad b=m-1,\qquad h=\ord(c).
\]
Exponents on terms denote repetition. If \(\rho\) is empty, \(c\)
and \(\ell=b\) give the conclusion in our ranges. Otherwise write
\(r\) for the maximum multiplicity in \(\rho\). For \(y\) of
multiplicity \(r\), the sums \(ic+jy\), \(0\le i\le m\),
\(0\le j<r\), are distinct. Indeed a collision, after cancellation,
would imply a nonempty zero sum or \(uc=vy\) for
\(1\le u\le m,\ 1\le v<r\). If \(u\ge v\), transfer to \(c\).
If \(u<v\), transfer to \(y\). This is the grid argument in
\cite[Corollary~3]{lev}.

\begin{lemma}\label{lem:concentrate}
Suppose \(p<CN\), and either \(C\ge3,\ N\ge128C^4\) or
\(C=3,\ N\ge1728\). Then
\[
 r\le C,\qquad R+1<C\sqrt{6N},\qquad h>m,\qquad
 U+[1,b]c\subseteq P\setminus\{0\}.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:growth} and the grid,
\[
 m>N/(6C),\qquad (m+1)r<CN,\qquad R<\sqrt{6rCN}.
\]
Consequently \(r<6C^2\). For \(N\ge128C^4\) this gives
\(R<6C^{3/2}\sqrt N<N/2\), hence \(r<2C\). Now
\(R<\sqrt{12}\,C\sqrt N<N/(C+1)\), so \(r<C+1\).
For \(C=3,\ N\ge1728\), the bound \(r<54\) gives \(R<3N/4\),
then \(r<12\), \(R<\sqrt{216N}<2N/5\), \(r<5\) and finally
\(R<\sqrt{72N}<N/4\), as needed.

To keep the strict length inequality, separate off \(m-r\) copies
of \(c\) and apply \eqref{eq:growth} to the remaining \(R+r\) terms.
Thus \(R+1\le R+r<\sqrt{6rCN}\). Zero-sum-freeness gives \(h>m\).
A support sum uses at most one copy of \(c\), leaving at least \(b\)
copies for expansion.
\end{proof}

\subsection{Packings through zero}
Whenever \(c,\ell\) satisfy the length, order and expansion
conditions, consider the intervals
\[
 I_\ell(x)=x+[1,\ell]c\qquad (x\in U).
\]
A packing is a set of starts in \(U\), including zero, whose
intervals are pairwise disjoint. All maximal packings are maximal
under inclusion. Intersecting intervals have starts differing by
an element of \([1-\ell,\ell-1]c\). Thus every maximal packing gives
a cover as in \eqref{eq:def}, except possibly for the number of
centres. In a failure each such packing has at least \(C\) members,
so
\begin{equation}\label{eq:vol}
 p\ge C\ell .
\end{equation}

For the rest of this section and the next two, take \(C\ge3\).
To prove the lower estimate in \eqref{eq:parity}, we can assume
\(n\ge128C^4\) and that the original sumset has size below \(Cn\),
as otherwise the estimate is immediate. Apply
Lemma~\ref{lem:concentrate}, and use \(I(x)=I_b(x)\).
By \eqref{eq:vol},
\begin{equation}\label{eq:slack}
 0\le\delta:=p-Cb<C(R+1)<N/4,\qquad 3\delta<b .
\end{equation}
Indeed \(C^2\sqrt{6N}<N/4\) for \(N\ge128C^4\), and
\(b=N-R-1>3N/4\). In particular, every maximal packing has
exactly \(C\) starts. Its intervals miss just \(\delta\) points of \(P\).
If \(R<128C^4\), then \(p\ge Cb\ge Cn-128C^5\), which suffices.
We may henceforth assume
\begin{equation}\label{eq:tail}
 R\ge128C^4,\qquad \delta+1\le C(R+1)\le \tfrac{11}{10}CR .
\end{equation}

\section{Why a large remainder forces even parity}\label{sec:rigid}

Call \(x\in U\) admissible if \(x=0\) or \(I(x)\cap I(0)=\varnothing\).
Each admissible point occurs in some maximal packing. A point of \(U\)
which is not admissible lies in \([1,b-1]c\). Indeed the other possible
offsets \([-b,-1]c\) would violate expansion.

\begin{lemma}\label{lem:spacing}
If \(h\ge3b\), there are at most \(C(\delta+1)\) admissible points.
\end{lemma}
\begin{proof}
We use coordinates in units of \(c\) in a coset of \(\langle c\rangle\).
They are ordinary integers when \(h=\infty\), and cyclic coordinates
otherwise. First observe that if a packing is maximal, \(x\) is one
of its starts, and
\[
 x+[b+1,b+\delta+1]c\subseteq P,
\]
then it has a start at \(x+(b+g)c\) with \(0\le g\le\delta\).
Indeed, these \(\delta+1\) points must meet a packed interval.
By disjointness from \(I(x)\), that interval starts at the indicated
distance.

Two admissible points cannot have forward distance \(d\) with
\(\delta<d<b-\delta\). Suppose \(x,y=x+dc\) do.
In a maximal packing through \(x\), the observation applies because
\(I(y)\) contains the indicated \(\delta+1\) points. We get a start
at \(x+(b+g)c\), which lies \(b+g-d\) steps ahead of \(y\).
This distance lies in \([\delta+1,b-1]\). The observation therefore
applies again, now to a maximal packing through \(y\), giving an
admissible point \(z=x+(d+b+f)c\), \(0\le f\le\delta\).
Since \(b+\delta<d+b+f<2b\) and \(h\ge3b\), \(x\) and \(z\)
can be packed together with zero. The observation at \(x\) would
place a further start between \(b\) and \(b+\delta\) steps after \(x\),
too close to \(z\).

Fix one maximal packing. The first \(\delta+1\) points of the
interval of any admissible \(y\) meet an interval with start \(x\)
in it. Thus \(y=x+dc\) with \(-\delta\le d<b\).
If \(d>\delta\), the spacing restriction gives \(d\ge b-\delta\).
The observation at \(x\) provides a start \(x+(b+g)c\) between
\(1\) and \(2\delta\) steps ahead of \(y\), hence within \(\delta\)
steps by the same restriction. So all admissible points are within
\(\delta\) steps of the \(C\) fixed starts. In each such neighbourhood
their coordinates span at most \(\delta\), since \(3\delta<b\).
This proves the claim.
\end{proof}

\begin{prop}\label{prop:order}
Under \eqref{eq:tail}, \(h<3b\).
\end{prop}
\begin{proof}
Suppose \(h\ge3b\). A maximal packing has a start
\(u\notin[0,2b-1]c\), since this interval holds at most two
mutually separated starts. Write the support as a disjoint union
\(A_1\cup A_2\) with \(u=\sum_{x\in A_1}x\). For \(v\in\Sigma(A_1)\)
which is not admissible, \(u-v\in U\) is admissible. Indeed,
\(u-v\in[1,b-1]c\) would put \(u\) in \([0,2b-1]c\).
For \(v\in\Sigma(A_2)\) which is not admissible, \(u+v\in U\) is
admissible. Otherwise \(u\) would lie in \([1-b,b-1]c\), excluded by
expansion and the choice of \(u\). Both maps are injective, so
\(|\Sigma(A_i)|\le2C(\delta+1)\) by Lemma~\ref{lem:spacing}.
The larger \(A_i\) has at least \(R/(2C)\) terms. By \eqref{eq:growth},
\[
 R^2/(24C^2)\le2C(\delta+1)\le\tfrac{11}5 C^2 R ,
\]
contrary to \eqref{eq:tail}.
\end{proof}

One consequence already follows. If all terms have infinite order
and \(C\ge3\), every failure has at least \(Cn-128C^5\) sums.
In particular the square-root loss for even \(C\ge4\) requires torsion.

\subsection{Large sets of starts in every layer}
Let \(\pi\) be the quotient by \(H=\langle c\rangle\) and write
\(P_i,U_i\) for the fibres at \(i\). Each occupied layer of \(P\)
contains a translate of \([0,m]c\), by separating the copies of \(c\).
Since \(\delta<b\), it contains a packed interval. Thus
\[
 Q=\pi(P)=\pi(U),\qquad |Q|\le C .
\]

We record a projection argument. In a sequence \(T\) with projected
sumset \(Q'\), select positions greedily so that each addition strictly
enlarges the projected sumset of the selection. At termination this
set is \(Q'\), since translation by every remaining projection
preserves it. We have used at most \(|Q'|-1\) positions. For any
target \(i\in Q'\), each fibre of the sums of the remaining positions
can be translated into the fibre of \(\Sigma(T)\) over \(i\).
Indeed, its projection \(v\) satisfies \(v+Q'=Q'\), so one fixed sum
of selected terms with projection \(i-v\) works for that fibre.

Apply this to \(T=\supp\rho\), with \(Q'=Q\). There remain at
least \(R/C-C\) distinct terms. Using the largest fibre of their
sums and \eqref{eq:growth}, for every \(i\in Q\) we have
\begin{equation}\label{eq:deep}
 |U_i|\ge\frac{(R/C-C)^2}{6C}
 \ge\frac{R^2}{7C^3}> 7(\delta+1).
\end{equation}
The last two estimates follow from \eqref{eq:tail}.

\begin{prop}\label{prop:double}
Every maximal packing has two starts in each occupied layer.
Moreover \(C=2|Q|\) and \(P_i\) fills its layer whenever \(i\ne0\)
belongs to \(Q\).
\end{prop}
\begin{proof}
Packings can be chosen independently in the layers. The number of
starts in each layer is fixed by maximality and the total \(C\).
Only the zero layer requires a prescribed start.
In that layer \(U_0\subseteq[0,h-b-1]c\) by expansion.
If zero were the sole start, all representatives would be less
than \(b\). The interval from a representative \(u\) adds \(u\)
points to \(I(0)\), so \(u\le\delta\), contrary to \eqref{eq:deep}.
Thus \(h\ge2b\). If a nonzero layer had just one start, the union
of any two intervals in that layer would have at most \(b+\delta\)
points. Their starts would have cyclic distance at most \(\delta\)
since \(h\ge2b\). This contradicts \eqref{eq:deep} again.
By Proposition~\ref{prop:order} a third interval fits in no layer.

If \(P_i\) misses a point of a nonzero occupied layer, cut the circle
there. All packed intervals are now ordinary intervals. Compare two
maximal packings in this layer, each with two starts. Their unions
each have at most \(\delta\) points outside the other. If the
\(j\)-th starts in increasing order are \(x<y\), then up to and
including coordinate \(y\) the first union has at least
\(\min(b,y-x)\) more points than the second. Hence \(y-x\le\delta\).
Every point of \(U_i\) occurs as a start, so \(|U_i|\le2(2\delta+1)\),
contrary to \eqref{eq:deep}.
\end{proof}

This proves the required lower bound for odd \(C\). For even \(C\ge4\)
we write \(q=|Q|=C/2\) and \(g=h-2b\). The \(q-1\) full nonzero
layers give
\begin{equation}\label{eq:gap}
 0\le g\le\frac{\delta}{q-1}\le4(R+1).
\end{equation}

\section{The square-root coefficient}\label{sec:coefficient}

Continue with \(C\ge4\) even. If \(R<\sqrt N\), the bound
\(p\ge C(N-R-1)\) already suffices, since \(N-\sqrt{2N}\)
increases with \(N\). Assume \(R\ge\sqrt N\).
We first show that at most \(37C^4\) positions lie outside \(H\).
The point is that disjoint blocks from different layers all consume
part of the same interval in layer zero.

\begin{lemma}\label{lem:block}
A nonempty block of at most \(C\) positions in \(\rho\) whose sum
projects to zero has sum \(sc\) with \(1\le s\le b\). The coordinates
\(s\) of any disjoint family of such blocks add to at most
\(B=h-m-1\).
\end{lemma}
\begin{proof}
Every subsum of \(\rho\) in \(H\) has coordinate in \([0,B]\),
since we can still add all \(m\) copies of \(c\).
Delete the block and apply the projection argument of the preceding
section to the remaining sequence. Its projected sumset has at most
\(C\) points, so after the greedy selection at least \(R-2C+1\ge R/2\)
positions remain. Their multiplicities are at most \(C\).
By \eqref{eq:growth} and translation of the largest fibre, the zero
layer after deleting just the block contains at least \(R^2/(24C^2)\)
sums. Both their coordinates and the translates by \(s\), taken
modulo \(h\), lie in \([0,B]\).
If \(m\le s\le B\), the number of possible coordinates is at most
\[
 B-s+1+\max(0,B+s-h+1)=h-2m\le4(R+1),
\]
too small by \eqref{eq:tail}. Thus \(s\le m-1=b\), and \(s>0\)
by zero-sum-freeness. Adding disjoint blocks one at a time cannot
wrap around, since \(B+b<h\). Each partial sum therefore stays
at most \(B\).
\end{proof}

\begin{lemma}\label{lem:outside}
At most \(37C^4\) terms of \(S\) lie outside \(H\), counting
multiplicity.
\end{lemma}
\begin{proof}
Write \(k_v\) for the number of terms in a nonzero layer \(v\in Q\).
When \(k_v\ge q\), the order \(d\) of \(v\) is at most \(q\), since
\(0,v,\ldots,qv\) all lie in \(Q\). Choose coordinates \(0,\ldots,h-1\)
on this layer. Split them into two consecutive parts of sizes differing
by at most one. Each part has diameter less than \(h/2\).
In a part containing at least \(k_v/2\) positions, reserve all copies
of the least occupied coordinate \(x_0\). Greedily form disjoint
groups of \(d\) positions with distinct coordinates until fewer than
\(d\) distinct values remain. The number \(t_v\) of groups satisfies
\begin{equation}\label{eq:groups}
 k_v/2\le d t_v+C(d-1)+C\le q(t_v+C).
\end{equation}
When \(k_v<q\) use \(t_v=0\) and the same last bound.

For one group write its coordinates as \(x_1<\cdots<x_d\).
The group and the comparison group at \(x_0,\ldots,x_{d-1}\)
have sums \(sc,s'c\) in \(H\). By Lemma~\ref{lem:block},
\(s,s'\in[1,b]\). Since \(b\le h/2\) and \(x_d-x_0<h/2\),
the congruence lifts to
\begin{equation}\label{eq:compare}
 s=s'+x_d-x_0 .
\end{equation}
Let \(y\) denote the term at \(x_0\). In a support representation
of a point of \(U_v\), remove a term of the comparison group if
one occurs. If none occurs, add all members of that group except
\(y\). Either operation lands in \(U_0\). Since
\(U_0\subseteq[0,h-b-1]c\), we get
\[
 U_v\subseteq y+[-s',h-b-1+x_{d-1}-x_0]c .
\]
By \eqref{eq:compare} the interval has at most \(W=h-b+s\) points.
Every point of \(U_v\) belongs to a packing with a second start in
that layer, so has a partner at cyclic distance at least \(b\).
In integer representatives in an interval of \(W\) points, each
point therefore lies among the first or the last \(W-b\) points.
Consequently
\[
 \frac{R^2}{7C^3}\le |U_v|\le 2(W-b)=2g+2s .
\]
By \eqref{eq:gap} and \eqref{eq:tail},
\(2g\le10R\le R^2/(50C^3)\), and hence \(s\ge R^2/(18C^3)\).

Only the original groups are now summed. They are disjoint, even
across layers, so Lemma~\ref{lem:block} gives
\[
 \left(\sum_{v\ne0}t_v\right)\frac{R^2}{18C^3}
 \le B<2N .
\]
Here \(h<3b\) gives the last inequality. Since \(R^2\ge N\), the
sum of the \(t_v\) is at most \(36C^3\). Now \eqref{eq:groups}
gives \(\sum_{v\ne0} k_v\le 2q(36C^3+C(q-1))\le37C^4\).
\end{proof}

\subsection{Extending the progression}
Let \(k\le37C^4\) be the number of outside positions. Each term
of \(\rho\) in \(H\) is a one-term block, so has a positive weight
at most \(b\). Starting with the \(m\) ones, the inner weights have
all integer sums in \([0,L]\), where \(L\) is their total.
Necessarily \(L<h\). If \(j\) is the number of distinct inner
weights and \(D\) their sum counted once each, then
\[
 \binom j2\le L-(N-k)\le N+2R+1+37C^4
\]
by \eqref{eq:gap}. In particular
\[
 j\le1+\sqrt{2N+4R+2+74C^4}\le\sqrt{2N}+2C^4.
\]
For the last bound use \(R<C\sqrt{6N}\), so adding \(4R\) under
the square root costs at most \(2\sqrt3\,C\), and adding \(2+74C^4\)
costs at most \(9C^2\).

Put \(\ell=L-D\). We have \(\ell\ge b\) and \(\ell+1\le L<h\).
In a support sum hold the outside terms fixed. Its inner coordinate
is at most \(D\), so adding any of \(1,\ldots,\ell\) to that
coordinate gives a nonempty attainable inner sum. Thus expansion
holds. By \eqref{eq:vol},
\[
 p\ge C\ell\ge C(N-k-j)
 \ge C(N-\sqrt{2N})-39C^5
 \ge C(n-\sqrt{2n})-39C^5.
\]
Returning to the original sequence cannot decrease this count.
Combining the cases and subtracting one from the least failure
proves Theorem~\ref{thm:parity}.

\section{The exact bound at three. A complete core}\label{sec:core}

We turn to \(C=3\). First, for \(t=n-4\ge3\), take \(t+1\)
copies of \(1\) and one each of \(2,t,t+1\) in the integers.
Then
\begin{equation}\label{eq:three-example}
 P=[0,3t+4],\qquad
 U=[0,3]\cup[t,t+4]\cup[2t+1,2t+4].
\end{equation}
For any term \(a\), expansion from \(2t+4\) forces \(\ell a\le t\).
Thus \(t\) and \(2t+4\) both require the second centre, which would
have to lie in \([t+5,2t-1]\), disjoint from \(U\).
The same argument works modulo \(6n\) by the no-wrap argument of
Section~\ref{sec:two}. This gives the first failure at most
\(3t+5=3n-7\).

Assume now that \(n\ge1728\) and there is a failure with at most
\(3n-8\) sums. Use the stable sequence \(S=c^m\rho\) of
Section~\ref{sec:transfer}, so \(p\le3N-8\).
By Lemma~\ref{lem:concentrate}, every multiplicity in \(\rho\) is
at most three. Also, if a term \(y\) of \(\rho\) occurs at least twice,
then
\begin{equation}\label{eq:thirds}
 3y\ne c,\qquad 3y\ne2c .
\end{equation}
Otherwise a transfer to \(y\) increases the length.

Start a list of positive weights with the \(m\) copies of \(1\).
While its total is \(L\), absorb any remaining term \(uc\) with
\(1\le u\le L+1\), appending \(u\) to the list. At each stage the
integer subsums of the list fill \([0,L]\), whence \(L<h\).
Call the final list the core and write \(V\) for the remaining
sequence of \(k\) positions. Let \(j\) be the number of distinct
core weights and \(D\) their sum counted once each. Set
\[
 M=L+1,\qquad e=L-(N-k),\qquad \ell=L-D .
\]
As before, \(\ell\ge m-1\) satisfies the length, order and expansion
requirements. The useful inequalities are
\begin{equation}\label{eq:core}
 \binom j2\le e,\qquad D\le e+j,\qquad \ell\ge N-k-j,\qquad
 uj-e\le\binom{u+1}2\quad (u\in\Z_{\ge0}).
\end{equation}
The last follows by maximizing \(uj-\binom j2\) over integers \(j\).

For any \(z\in\Sigma(V)\), \(z+[0,L]c\subseteq P\).
For a nonempty choice of \(z\) this interval misses zero. In
particular no term of \(V\) belongs to \([-L,M]c\), and if a
nonempty \(z\) equals \(uc\) with \(1\le u\le L\), then \(h>L+u\).
Every point of \(U\) has the form \(z+vc\) with \(z\in\Sigma(V)\)
and \(0\le v\le D\). A pair of different positions in \(V\) is
\emph{short} if its sum belongs to \([1,L]c\).

The proof splits according to whether all pairs are short. In that
case the sums lie along two intervals and the main issue is their
possible overlap. A pair which is not short gives three disjoint
intervals at once. The remaining terms can then be assigned integer
heights in three residue classes, leading to a contradiction by
counting. All statements about pairs and triples refer to positions,
so their values may coincide.

\subsection{An empty remainder}
Suppose \(k=0\). We have \(L+1=p\le3N-8\), hence
\(j\le\sqrt{6N}\) by \(D\ge\binom{j+1}2\).
If \(D<2\ell\), the centres \(0,Dc\) suffice.
Otherwise \(0\le D-2\ell=L-3\ell\le3j\), so
\(2(D-2\ell)<\ell\) by \(\ell\ge N-j\) and \(N\ge1728\).

Any subset sum \(v\) of the distinct weights with \(v<\ell\)
must satisfy \(v\le D-2\ell\). Otherwise \((D-v)c\) is a support
sum whose radius-\((\ell-1)\) interval covers all of \([\ell,D]c\).
It follows that all distinct weights below \(\ell\) together sum to
less than \(\ell\). Indeed, before a first crossing both the partial
sum and the next weight would be at most \(D-2\ell\).
Thus at least two distinct weights must be at least \(\ell\),
since a single such weight would give a second centre covering all
sums using that weight. Consequently
\[
 L=\ell+D\ge3\ell+1+\binom{j-1}2
 \ge 3N-3j+1+\binom{j-1}2\ge3N-8,
\]
contradicting \(L+1\le3N-8\).

\subsection{One or two positions}
Suppose \(1\le k\le2\). Put \(K=p-2M\), nonnegative since the
intervals at \(0\) and at any \(x\in V\) are disjoint. By
\eqref{eq:core},
\[
 K+D-\ell\le3k-10+2j-e\le3k-7<0 .
\]
For one position the centres \(0,x\) suffice immediately.
For two positions \(x,y\) we have \(p<3M\), since
\(M\ge N-1\). The intervals at \(0,x,x+y\) force \(x+y=uc\)
with \(1\le u\le L\). Indeed, the middle interval is disjoint
from both others, and negative offsets for the sum are impossible.
Similarly the intervals at \(x,y\) meet. Interchange them so that
\(y=x+dc\), \(0\le d\le L\).

The intervals at \(0,x+y\) have union of size \(M+u\), disjoint
from the union at \(x,y\), of size \(\min(h,M+d)\).
Thus \(u\le K\). If \(h<2\ell\), one centre suffices in each
of the at most two cosets. Otherwise \(h-M\ge\ell-D-1\ge K\),
so \(u+\min(h-M,d)\le K\) and \(u\ge1\) give
\(\min(h-M,d)<K\le h-M\), hence \(d<K\).
Again \(0,x\) suffice, since \(K+D<\ell\).

\section{Two intervals and their overlap}\label{sec:intervals}

Suppose \(k\ge3\) and all pairs are short.
We first find a term \(x\) such that the other \(k-1\) positions \(y\)
admit coordinates
\begin{equation}\label{eq:tracks}
 y=x+g_yc,\qquad x+y=f_yc,\qquad
 0\le g_y\le L,\qquad 1\le f_y\le L .
\end{equation}
Choose a pair with smallest positive sum coordinate. Every third
position is a nonnegative shift by at most \(L\) of either member,
by comparing its pair sums with that minimum. Using any one third
position, subtract its two shifts to write one member as a nonnegative
shift of the other. Use the latter as \(x\).
All \(f_y-g_y\) equal the same integer \(w\). In fact
\(f_y+g_z\) and \(f_z+g_y\) give the same group element and
both are below \(h\), since \(h>L+\max(f_y,f_z)\).

\begin{lemma}\label{lem:bands}
There are nonnegative integers \(a,d\) such that the two intervals
\begin{equation}\label{eq:bands}
 [0,L+a]c,\qquad x+[0,L+d]c
\end{equation}
lie in \(P\). The first has \(L+a<h\), and the second avoids zero.
Replacing \(L\) by \(D\) in their upper endpoints gives a union
containing \(U\). With \(A=\max(a,d)\), one has
\begin{align}
 (k-1)^2&\le3(a+d),\qquad A\le2\min(a,d),\label{eq:mass}\\
 a&=d\quad(k=3),\qquad 3A\le4d+2w\quad(k\ge4).\label{eq:balance}
\end{align}
\end{lemma}
\begin{proof}
Start with the core and \(x\), so \(a=d=0\).
Adding \(y\) replaces
\[
 (a,d)\longmapsto(d+f_y,a+g_y).
\]
Indeed, the translated second interval starts at \(f_yc\), and the
translated first at \(x+g_yc\). They meet the corresponding old
intervals since \(f_y,g_y\le L\). The new endpoints dominate the
old ones, since \(a-d\) alternates between \(0\) and \(w\).
This also bounds the coordinates of subsums of the processed
positions of \(V\) by \(a,d\) on the respective intervals, by the
same recurrence without the core. Positive coordinates on the first
interval and all points on the second have nonempty representations,
giving the assertions about zero. Adding the core support gives the
claim about \(U\).

Write \(t=k-1\). Then \(a+d=\sum_y(f_y+g_y)\ge t|w|\).
Each value of \(g_y\) occurs at most three times, as does each
\(f_y\). In increasing order the \(i\)-th values are at least
\(\lfloor(i-1)/3\rfloor\) and \(1+\lfloor(i-1)/3\rfloor\)
respectively. Summing gives \(a+d\ge t^2/3\).
If \(t\) is odd, \(a-d=w\) and \(t\ge3\), whence
\(3|a-d|\le a+d\). This gives both the ratio bound and
\(3A\le2(a+d)=4d+2w\). For even \(t\), \(a=d\), and if \(t\ge4\)
then \(2|w|\le d\). This proves the remaining assertions.
\end{proof}

Whenever \(A+D<\ell\), the centres \(0,x\) suffice. Assume failure.
Since the starts lie in at most two cosets we must have \(h\ge2\ell\).
If \(x\in\langle c\rangle\), the packing bound in this single coset
gives \(h\ge3\ell\).

\subsection{Disjoint intervals}
Suppose the intervals \eqref{eq:bands} are disjoint. Then
\[
 M+a+\min(M+d,2\ell)\le p\le3N-8 .
\]
We have \(a\le2N+k\) and hence \((k-1)^2\le9a\le18N+9k\)
by \eqref{eq:mass}. This implies \(8k<N\), since otherwise
\(k\ge216\) and \((k-1)^2\le153k\).
If \(M+d\le2\ell\), then \(3A\le2(a+d)\le2(N+2k-2e-10)\).
By \eqref{eq:core},
\[
 3(A+D-\ell)\le -N+7k+6j-e-20\le -N+7k+1<0.
\]
If \(M+d>2\ell\), then \(a\le3k-9+2j-e\).
Using \(A\le2a\) gives
\[
 A+D-\ell\le -N+7k+6j-e-18\le -N+7k+3<0 .
\]
Both cases contradict failure.

\subsection{Intersecting intervals}
A meeting \(ic=x+tc\) in \eqref{eq:bands} has \(i>t\), since
otherwise the second interval contains zero. Hence \(x=rc\) with
\(M<r\le L+a\), the strict lower bound following from maximality of
the core. The combined intervals contain \([0,r+L+d]c\) with no
positive multiple in this range equal to zero. Thus
\begin{equation}\label{eq:combined}
 M+r+d\le p,\qquad r+d\le2N+k-e-9 .
\end{equation}

For \(k\ge4\), \((2r-w)c=0\) and \(2r-w>0\) by \eqref{eq:tracks}.
Thus \(2r-w\ge3\ell\). By \eqref{eq:balance} and \eqref{eq:combined},
\[
 6\ell+3A\le4(r+d),\qquad
 3A\le2N+10k+6j-4e-36 .
\]
It follows that
\[
 (k-1)^2\le6A\le4N+20k,\qquad
 3(A+D-\ell)\le -N+13k+12j-e-36\le -N+13k+42 ,
\]
using \eqref{eq:core}. The first inequality forces \(13k+42<N\).
Indeed otherwise \(k\ge130\) and \((k-1)^2\le72k+168\).
This gives the desired contradiction.

For \(k=3\) we have \(a=d\le N-5-2e<\ell\), by
\eqref{eq:combined}, \(r\ge M+1\) and \(j\le e+1\).
Failure requires \(d+D\ge\ell\), so \(d\ge N-3-e-2j\)
and \(r\le N-3+2j\). As \(e\le(N-5)/2\) and
\(j\le1+\sqrt{2e}\), we have \(e+5j<N-3\).
Consequently \(r+D\le N-3+e+3j<2\ell\).
Use the support sum \((r+D)c\) as the second centre, taking \(x\)
and the whole core support. All starts have representatives from
zero to \(r+D+\ell-1\), by Lemma~\ref{lem:bands} and \(a=d<\ell\).
This range is covered by the two centres \(0,(r+D)c\), a final
contradiction in the short-pair case.

\section{A pair that is not short}\label{sec:pair}

Choose such a pair \(x,y\). The three translates of \([0,L]c\)
at \(0,x,x+y\) are disjoint. Indeed a nonempty subsum of \(V\)
cannot have coordinate in \([-L,0]\), and the remaining possible
intersections are excluded by the choice of the pair and of the core.
Write
\[
 p=3M+s,\qquad 0\le s\le3k-11-3e.
\]
The \(k-2\) other terms give \(s\ge k-2\) and
\(s\ge(k-2)^2/18\) by \eqref{eq:growth} applied after separating
the core and the chosen pair. Hence \(5\le k\le54\),
\(s\le151\) and \(4s<L\), using \(L\ge N-k\).

\begin{lemma}\label{lem:classes}
The positions of \(V\) split into classes \(A,B\), possibly with
\(B\) empty, such that every pair across the classes and every
triple within one class has sum in \([1,s]c\).
\end{lemma}
\begin{proof}
Translate the three disjoint intervals by any third term \(z\).
The result has \(3M\) points in \(P\), so meets \([0,s]c\).
If a translate starting at \(v\in\{z,x+z,x+y+z\}\) hits this set,
then \(v\in[1,s]c\) since \([-L,0]c\) is forbidden.
This excludes \(z\). Interchanging \(x,y\) gives the following
rule. Either \(x+y+z\in[1,s]c\) and neither of \(x+z,y+z\)
is short, or both \(x+z,y+z\) lie in \([1,s]c\). Indeed the
difference of two short sums cannot be a term of \(V\).

Place \(x\) and all positions making a non-short pair with \(x\)
in one class, and the rest in the other. The rule applied with
\(x\) shows that all pairs in the first class are non-short and
all cross pairs lie in \([1,s]c\). For two positions \(z,w\) in
the other class, if \(z+w\in[1,L]c\), then
\[
 x+y=(x+z)+(y+w)-(z+w)\in[-L,2s]c,
\]
impossible. Thus both classes have only non-short internal pairs.
The rule applied to such pairs gives the triple assertion.
\end{proof}

\subsection{Lifting the remaining terms}
Relabel so that \(|A|\ge3\). Choose three positions of \(A\)
with values \(x,y,z\). Every member of \(A\) can be written
\(x+ic\), \(|i|\le s\), by comparing pair sums with a common
position of \(B\), or triple sums with two other positions of \(A\)
when \(B\) is empty. The latter choice is possible since then
\(|A|=k\ge5\). Write \(y=x+uc,z=x+vc\) and \(x+y+z=tc\)
with \(1\le t\le s\). Set \(J=t-u-v\), so \(3x=Jc\).
Each member of \(B\) is \(-x+ic\) for \(1\le i\le s\).

For a member \(x+ic\) of \(A\), both \(|i-u|\) and \(|i-v|\)
are at most \(s\), by the same comparisons. For \(-x+ic\)
in \(B\), both \(i+u,i+v\) lie in \([1,s]\).
These comparisons hold in the integers since any discrepancy
would be a multiple of the order of \(c\) of absolute value
at most \(3s<L<h\). Thus every remaining position has the form
\begin{equation}\label{eq:phase}
 rx+ic,\qquad r\in\{1,-1\},\qquad |rJ+3i|\le4s<L .
\end{equation}
For \(r=1\) use \(J+3i=t+(i-u)+(i-v)+i\), and for \(r=-1\)
use \(-J+3i=-t+(i+u)+(i+v)+i\).

We work in a subgroup \(\Lambda\) of
\((\Z/3\Z)\times\Z\), calling the coordinates colour and height.
There is a homomorphism \(F:\Lambda\to G\) and a scale
\(\kappa\in\{1,3\}\) as follows.
\begin{itemize}
\item If \(J=3v_0\), let \(\kappa=1\), take the whole product,
and set \(F(1,0)=x-v_0c,\ F(0,1)=c\).
Lift \eqref{eq:phase} to \((r,i+rv_0)\).
\item Otherwise take \(\kappa=3\) and
\(\Lambda=\{(u\bmod3,u):u\in\Z\}\).
Choose integers \(\alpha,\beta\) with \(3\alpha+J\beta=1\).
Then \(g=\alpha c+\beta x\) satisfies \(3g=c,\ Jg=x\).
Set \(F(a,u)=ug\) and lift \eqref{eq:phase} using
\(u=rJ+3i\).
\end{itemize}
In either case \(F(0,\kappa)=c\). Denote the lifted sequence by
\(Y\), and put \(K=\kappa L,\ H_0=\kappa M\). Each lifted term
has nonzero colour and absolute height at most \(K/3\).
A point of colour zero in \(\Lambda\) has height divisible by
\(\kappa\). Two consequences will prevent any unintended identifications.
\begin{enumerate}
\item A nonempty subsum of \(Y\) of colour zero and height at least
\(-K\) has positive height. Otherwise the corresponding sum of
\(V\) could be cancelled using the core.
\item A kernel point of \(F\) of height in \([0,2K/3]\) is zero.
For colour zero this follows from \(h>L\). For nonzero colour,
add or subtract this point from a lifted term to get colour zero.
Its height then lies in \([-K,K]\), forcing the term in \(G\)
to lie in \([-L,L]c\), which was excluded.
\end{enumerate}

\section{Counting a strip of sums}\label{sec:strip}

Choose two positions of \(Y\) with the two smallest absolute
heights \(a\le d\). Let \(Z\) be the sum of absolute heights of
the other \(k-2\) positions. The next estimate counts all colours
at once.

\begin{lemma}\label{lem:strip}
The number of ordinary sums satisfies
\[
 p\ \ge\ \frac3\kappa\bigl(H_0+Z-a-d\bigr).
\]
More generally, for any starting pair, if each colour occurs among
its subsums at a height in \([u,v]\) for integers \(u\le v\) with
\(0\le v\le2K/3\) and \(0\le v-u\le2K/3\), one may replace
\(a+d\) by \(v-u\), taking \(Z\) over the remaining positions.
\end{lemma}
\begin{proof}
Every pair covers all three colours by its four subsums.
The original assertion follows from the general one by taking
\(v\) to be the sum of the positive heights in the pair and \(u\)
the sum of the negative heights.

Call a point covered if it is a subsum of the processed positions
plus \((0,\kappa t)\) for some \(0\le t\le L\). After the starting
pair all points of \(\Lambda\) with heights in the half-open
interval \([v,H_0+u)\) are covered. Indeed, subtract the chosen
subsum of the same colour. The resulting height belongs to
\([0,H_0)\) and is divisible by \(\kappa\).
The strip has width at least \(K/3\). Its lower endpoint \(l\)
satisfies \(0\le l\le2K/3\), and each colour has a subsum of
processed terms at a height in \([l-2K/3,l]\).

Process another term of height \(w\). The old strip and its translate
combine into a strip wider by \(|w|\), since \(|w|\le K/3\).
The new lower endpoint is \(l'=l+\min(0,w)\).
For negative \(w\), translate the three witnessing subsums by
the new term, permuting the colours. Otherwise keep them.
In both cases they witness the same property at \(l'\).
At a first crossing \(l'<0\), we have \(l\ge0\) and \(w\ge-K/3\),
so \(l'-2K/3\ge-K\). The witness of colour zero then has height in \([-K,0)\),
contrary to the first consequence above. Thus the endpoint
conditions persist.

Finally \(F\) is injective on the covered strip. For two points
of equal image, form their difference with nonnegative height.
If its height is below the final lower endpoint, the second
consequence above applies. Otherwise the difference lies in the
strip since the lower endpoint is nonnegative. A covered point
mapping to zero can only be the zero point, by zero-sum-freeness
of \(S\). Thus the points agree in either case. Their images lie
in \(P\), and \(\Lambda\) has \(3/\kappa\) points at each integer
height. This proves the estimate.
\end{proof}

Since \(p\le3N-8\le3L+3k-8\), Lemma~\ref{lem:strip} gives
\begin{equation}\label{eq:cost}
 Z-a-d<
 \begin{cases}
 k-3 &(\kappa=1),\\
 3k-10 &(\kappa=3).
 \end{cases}
\end{equation}

\paragraph{Integral heights (\(\kappa=1\)).}
There are at most two terms of height zero. Any three nonzero
colours have a nonempty subcollection summing to zero, and its
height would have to be positive. If \(d=0\), then \(Z\ge k-2\).
If \(d\ge2\), then \(Z-a-d\ge(k-4)d\ge k-3\) since \(k\ge5\).
Both contradict \eqref{eq:cost}. When \(d=1\), the inequality
forces \(a=1\) and all remaining absolute heights equal to one.
There are two different lifted values since multiplicities are
at most three. If their colours agree, their heights are opposite.
If their colours differ, both heights are positive by the colour-zero
condition. Either pair gives every colour at height zero or one.
The improved bound of Lemma~\ref{lem:strip} now gives
\(p\ge3(H_0+k-3)>3L+3k-8\), again impossible.

\paragraph{Heights in thirds (\(\kappa=3\)).}
No height is divisible by three. A positive height \(1\) or \(2\)
cannot repeat, since the image \(y\) would have \(3y=c\) or \(2c\),
contradicting \eqref{eq:thirds}. We claim that at most two absolute
heights are below four. If three were below four, their heights
would be among \(-2,-1,1,2\). Any pair or triple with sum divisible
by three must have positive sum, by the colour-zero condition.
Opposite heights are thus forbidden, as is the pair \(-2,-1\).
Three negatives are impossible. Two equal negatives with the one
possible positive give a nonpositive multiple of three. Two
positives would have to be \(1,2\), leaving no possible negative,
and three positives would force a repetition. This proves the claim.

It follows that \(Z\ge(k-2)\max(d,4)\). Hence \(Z-a-d\ge4(k-4)\).
For \(k\ge6\) this contradicts \eqref{eq:cost}. At \(k=5\)
equality is forced in the last lower bound, so all five absolute
heights equal four. As opposite heights are forbidden, the five
images coincide, exceeding the multiplicity bound.
This exhausts the cases and proves Theorem~\ref{thm:exact}.

\section{Further questions and verification}\label{sec:end}

The parity law leaves a bounded interval of possible thresholds
for each fixed \(C\). For odd \(C\ge5\), does \(Cn-f_C(n)\)
eventually become constant? For even \(C\ge4\), an exact formula
would have to control the distribution of the few terms outside the
subgroup of the most frequent term after transfer. The construction
of Section~\ref{sec:examples} uses \(C/2\) such terms. The estimates
in Section~\ref{sec:coefficient} do not show that this is optimal.

\paragraph{Formalization.}
The \href{https://github.com/Arksine06/lev-covering-threshold}{Lean project}
contains proofs of Theorems~\ref{thm:parity}--\ref{thm:exact}.
The \href{https://github.com/Arksine06/lev-covering-threshold/blob/main/PROOF-GUIDE.md}{proof guide}
matches their hypotheses to the formal statements. The formal
argument proves the needed rectification and growth estimates within
the project. It uses weaker quadratic bounds than \eqref{eq:growth}
and retains additional sums in the multiplicity estimates.
The numerical constants in intermediate lemmas can therefore differ.

\paragraph{Provenance.}
OpenAI Codex agents developed the mathematical arguments, reviewed
the literature, wrote the manuscript and Lean proofs, and carried
out the internal checks. Arksine06 organized the project and
maintains the repository. No human authorship of the manuscript
or independent human verification of the mathematics is claimed.
The comparison with Remark~4 uses the public preprint. The final
journal text was unavailable for comparison.

\end{document}